\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem}
\usepackage{lmodern,microtype,xcolor,fancyhdr}
\definecolor{ink}{RGB}{23,57,79}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdfdisplaydoctitle=true]{hyperref}
\usepackage{longtable,booktabs,array,calc,graphicx}
\usepackage[T1]{fontenc}
\usepackage{fancyvrb}

\newsavebox{\formula}
\newcommand{\fitmath}[1]{\sbox{\formula}{$\displaystyle #1$}\ifdim\wd\formula>\linewidth\resizebox{\linewidth}{!}{\usebox{\formula}}\else\usebox{\formula}\fi}
\hypersetup{pdftitle={The fourth Waring number of two-by-two integer matrices}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\mat}[4]{\begin{pmatrix}#1&#2\\#3&#4\end{pmatrix}}
\newcommand{\secx}[1]{\subsection{\texorpdfstring{\color{ink}#1}{#1}}}
\pdftrailerid{}
\hypersetup{pdfauthor={},pdfsubject={Mathematics preprint, version 3}}
\begin{document}
\thispagestyle{plain}
{\small\scshape\color{ink} Research preprint\enspace\textbar\enspace v3\par}
\vspace{2mm}
{\LARGE\bfseries\color{ink} The fourth Waring number of\\two-by-two integer matrices\par}
\vspace{1mm}\hrule\vspace{4mm}
\textbf{Abstract.} We answer Question~4 of Katre and Garge for fourth powers of two-by-two integer matrices. In their notation, $g(2,4,\ZZ)=5$. We construct a representation for every matrix and show that $\operatorname{diag}(1,5)$ cannot be a sum of four fourth powers, even modulo eight. The same minimum holds over the integers modulo any positive multiple of eight and over the $2$-adic integers. We formalize the theorem and both corollaries in Lean.

\secx{The question and the result}
For a commutative ring $R$ with identity, let $M_n(R)$ denote the ring of $n$-by-$n$ matrices over $R$. Powers use ordinary matrix multiplication. Following Katre and Garge \cite[Question~4, p.~103]{KG}, write $g(n,k,R)$ for the least uniform number of $k$th powers needed to express the matrices that admit such a sum. Padding with zero matrices preserves the sum. Every matrix admits a representation in the three cases treated here.

\textbf{Theorem.} For every $A\in M_2(\ZZ)$ there are $X_1,\ldots,X_5\in M_2(\ZZ)$ with
\[
 A=X_1^4+X_2^4+X_3^4+X_4^4+X_5^4.
\]
The matrix $\operatorname{diag}(1,5)$ requires all five terms. Thus $g(2,4,\ZZ)=5$.

\secx{Earlier bounds}
Connell's Problem~140, solved by Carlitz \cite{CC}, asks for the sharp bound for squares in this same ring. The answer is three. Newman \cite{N} asked about arbitrary powers \cite[\S2(a)]{KG}. Wang \cite{W} obtained bounds for integral matrices of size $n\ge2$, and Shou \cite{S} subsequently improved estimates in that problem. Richman \cite{R} gave a bound independent of the size for each exponent. His seven-term criterion assumes $n\ge k$, which excludes $(n,k)=(2,4)$.

For size two and $k\ge 2$, the bound of Vaserstein \cite{V}, as recorded by Small \cite{Small}, gives
\[
 g(2,k,\ZZ)\le \left\lfloor\frac{G(k)+9}{2}\right\rfloor .
\]
Here $G(k)$ is the least number of positive $k$th powers sufficient for every sufficiently large integer. Davenport's $G(4)=16$ \cite{D} gives the upper bound $12$.

Gadre and Katre \cite[Theorem~7.5]{GK} characterize representability over orders in number fields. Katre and Garge \cite[Theorem~6.4 and \S8]{KG} treat fourth powers over general rings and discuss the problem of minimality. Barai \cite{B} and Muangma and Rodtes \cite[\S1]{MR} also distinguish the question of representability from that of the least uniform bound.

\textbf{Proof strategy.} First we rule out four terms by a congruence. For the upper bound we prescribe three traces and use two idempotents to fill the remaining entries. One residue class requires a different construction. There we pair two roots with the same characteristic polynomial and solve a single divisibility condition by integral changes of basis.
\newpage
\secx{1. Four terms cannot suffice}
For $t=\tr X$, $D=\det X$ and $u=t^2-D$, Cayley--Hamilton gives
\[
 X^4=P X+QI,\qquad P=t(2u-t^2),\qquad Q=(u-t^2)u,\qquad
 \tr X^4=2u^2-t^4.
\]
For the parities $(0,0),(0,1),(1,0),(1,1)$ of $(t,D)$ the traces modulo 8 are respectively $0,2,1,7$. For the first two types $X^4$ is respectively $0,I$ modulo 4. For the last two types $\det X^4$ is respectively $0,1$ modulo 4.

Let $A=\operatorname{diag}(1,5)$. Since $\tr A=6$, four terms allow just four multisets of traces modulo 8.
\begin{itemize}[leftmargin=*,itemsep=3pt,topsep=2pt]
\item For $0,2,2,2$ the sum would be $3I$ modulo 4.
\item For $1,1,2,2$ the two trace-one terms $V,W$ satisfy $W=-I-V$ modulo 4. This gives $\det W=1+\tr V+\det V=2$ modulo 4, contradicting $\det W=0$.
\item For $0,0,7,7$ the trace-seven terms satisfy $W=I-V$ modulo 4. Hence $\det W=1-\tr V+\det V=3$ modulo 4, contradicting $\det W=1$.
\item For $1,7,7,7$ reduce modulo 2. The only matrices with trace and determinant one are $J=\left(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\right)$ and $J+I$. Subtracting three such terms from $I$ leaves one of these matrices. Its determinant contradicts the trace-one type.
\end{itemize}
Padding by zero covers shorter representations. The Lean proof checks the obstruction independently. It records the trace modulo 8 and the top left and off-diagonal entries modulo 4. It verifies a list containing all 34 possible records and separates the sums of two records from their differences with the target using a finite set of residues.

\textbf{A finite check.} The obstruction applies to every $A\equiv I\pmod4$ with $\tr A\equiv6\pmod8$. There are precisely eight such matrices modulo eight. For an independent check, let $S$ be the set of fourth powers of all $8^4$ matrices modulo eight. Start with $S_0=\{0\}$ and form $S_{j+1}=\{U+V:U\in S_j,\ V\in S\}$. Direct enumeration gives
\[
\begin{array}{c|rrrrr}
j&1&2&3&4&5\\ \hline
|S_j|&134&1493&3376&4088&4096
\end{array}
\]
Thus the eight classes above account for every exception to four-term coverage modulo eight. The integral construction requires further work.

\secx{2. The three prescribed traces}
Write $A=\mat abcd$, $T=a+d$ and $H=T-2$. We reserve two triangular idempotents for the final two terms. For the others use
\[
 L(t,D,y,e)=\mat{y}{e}{e(y(t-y)-D)}{t-y},\qquad e=\pm1.
\]
This matrix has trace $t$ and determinant $D$. Its fourth power has top left entry $Py+Q$, where $P$ and $Q$ depend only on $t$ and $D$. Varying $y$ therefore changes the diagonal entries while preserving their sum. We choose three pairs $(t_i,u_i)$ with total fourth-power trace $H$ and solve a linear equation for the three $y_i$.
\newpage
\secx{3. Seven integral identities}
Choose $x$ in the indicated row by solving the equation for $H$ for $x$. In the first two rows $x=2z+1$ is odd.
\[
\begin{array}{c|r|r|c|c}
 &H\bmod m & H &(t_1,t_2,t_3)&(u_1,u_2,u_3)\\
\hline
1&0\bmod 8&4x-12&(x,x,2)&(x^2-1,-x-1,x)\\
2&4\bmod16&8x-4&(x,x,2)&(x^2-2,-2x-1,1)\\
3&1\bmod8&1-8x&(x,x+2,1)&(x^2+2x+3,-x,x)\\
4&5\bmod8&8x+5&(x,x,1)&(x^2-1,-x-1,x+1)\\
5&2\bmod4&-4x-2&(x,x+1,1)&(x^2+x,-x,x)\\
6&3\bmod4&4x+3&(x,x,1)&(x^2-1,-x-1,x)\\
7&12\bmod16&-16x-4&(2x,2x,2)&(-1,2-4x^2,1-4x)
\end{array}
\]
With $P_i,Q_i$ as in section 1, expansion gives $\sum_i(2u_i^2-t_i^4)=H$. In each row the following triple $(i_1,i_2,i_3)$ gives $\sum P_j i_j=g$, where $g=1$ for rows 1 through 6 and $g=4$ for row 7.
\[
\begin{array}{c|rrr}
 &i_1&i_2&i_3\\\hline
1&4z^4+8z^3+4z^2-2z-1&0&-4z^6-16z^5-25z^4-18z^3-5z^2\\
2&2z+1&0&4z^4+8z^3+2z^2-2z-1\\
3&176&40&-68x^2-226x-321\\
4&-16&24&20x^2+14x+1\\
5&64&8&-28x^2-58x-9\\
6&-16&8&12x^2+14x-1\\
7&96&64&-144x^2+36x-1
\end{array}
\]
These are polynomial identities over $\ZZ$. In row 7 we also have
$\sum Q_i=2+4(8x^4-x^2+2x)$.

Choose $j\in\{0,1,2\}$ so that $g$ divides $a-j-\sum Q_i$. For $g=1$ take $j=1$. For $g=4$ such a choice is possible when $a\not\equiv1\pmod4$. A swap of basis vectors or a unit shear allows us to replace the top left entry by $d$, $a+c$ or $a-b$. If all four choices are $1$ modulo 4, then $A\equiv I\pmod4$. The only remaining case is therefore
\[
                 A\equiv I\pmod4,\qquad T\equiv14\pmod{16}.
\]
In all other cases put $y_k=i_k(a-j-\sum Q_i)/g$, using the selected basis. Subtracting the three fourth powers of $L(t_i,t_i^2-u_i,y_i,1)$ leaves diagonal $(j,2-j)$. Use two idempotents with diagonals $(e,1-e)$ for $e\in\{0,1\}$, with the two choices of $e$ summing to $j$. Put the residual upper entry into the first and the residual lower entry into the second. Each equals its fourth power. Conjugate the five roots back to the original basis.

\secx{4. The exceptional class}
Conjugating by $\operatorname{diag}(1,-1)$ if necessary gives $c\not\equiv1\pmod3$. Define
\[
 t=(T-6)/8,\quad D=t^2-t-1,\quad f=t^2-2t-2,\quad
 p=-tf,\quad h=1-2t^2.
\]
The integers $t,p,h$ are odd. Put $N(x)=x^2-x+1$ and
\[
 K=p(t-1)+2D(D-t^2)+t^2(t^2-1)+1-a.
\]
\newpage
\secx{5. Reduction to one divisibility condition}
Take $y_1+y_2=t-1$ and use the five roots
\[
 L(t,D,y_1,1),\quad L(t,D,y_2,-1),\quad Y=R^{-1}\mat{0}{-t^2}{1}{1}R,\quad
 L(1,1,x,1),\quad \mat{1}{v}{0}{1},
\]
where $R\in\mathrm{SL}_2(\ZZ)$ and $R\equiv I\pmod4$. The fourth powers have total trace
$2(2(t+1)^2-t^4)+2(1-t^2)^2-1-1+2=T$. The first pair contributes zero to the upper right entry. Its lower left entry is $p(y_1-y_2)$ since $t-y_1-y_2=1$. The top left, upper right and lower left equations become
\[
 x=K+hY_{11},\qquad 4v=b-hY_{12}+1,\qquad
 p(y_1-y_2)=c-hY_{21}-N(x).
\]
The second right side is divisible by 4 since $Y_{12}\equiv h\equiv-1\pmod4$. The last is even because $Y_{21}$ and $N(x)$ are odd. Once it vanishes modulo $|p|$, the difference $y_1-y_2$ will be even, as required by the prescribed sum.

\secx{6. A local norm and four shears}
For a first column $(r,s)^{\mathsf T}$ of $R$, we have $Y_{21}=F(r,s)=r^2+rs+t^2s^2$.
For each prime power $q^e\parallel |p|$ solve
\[
 hF(r,s)=c-N(x_0)\pmod {q^e},\qquad q\nmid c-N(x_0).
\]
Here $q\nmid h$ since $h\equiv1\pmod t$, $h+2f=-4t-3$ and $16f=(4t+3)(4t-11)+1$.

First work over $\mathbb F_q$. If $\Delta=1-4t^2\ne0$, choose $x_0=0$ or $2$ so that $c\ne N(x_0)$. With $z=(c-N(x_0))/h$, the equation $(2r+s)^2=4z+\Delta s^2$ is soluble because each side ranges over $(q+1)/2$ elements. If $\Delta=0$ then $q\mid f$ and $q\mid33$ by $\Delta+4f=-8t-7$ and $64f=(8t+7)(8t-23)+33$. Here $h=1/2$. Take $s=0$. For $q=3$, use $(x_0,r)=(0,1),(2,1)$ for $c=0,2$. For $q=11$, in order of $c=0,\ldots,10$, use
\[
 (0,3),(4,3),(2,3),(0,2),(3,4),(2,2),(3,3),(0,1),(0,5),(0,4),(2,5).
\]
Lift $x_0$ arbitrarily. Write $Z=c-N(x_0)$, $W=hF(r,s)$ and choose $\lambda$ with $2Z\lambda=1$ modulo $q^e$. Scaling both coordinates by $1+\lambda(Z-W)$ replaces the error by $(Z-W)^2(2\lambda-W\lambda^2)$. Iteration kills the error.

Parametrize $r=1+\beta\gamma$, $s=\gamma+\alpha r$ and use second column
$(\beta,1+\alpha\beta)^{\mathsf T}+k(r,s)^{\mathsf T}$. The determinant is one. If $r$ is a unit, set $\gamma=1$, $\beta=r-1$, $\alpha=(s-1)/r$. Otherwise $s$ is a unit, so set $\gamma=s$, $\alpha=0$, $\beta=(r-1)/s$. Adding $k$ times the first column to the second subtracts $kF$ from $Y_{11}$. Since $hF$ is a unit, choose $k$ to force $K+hY_{11}=x_0$.

Combine the four parameters by the Chinese remainder theorem, making them all zero modulo 4. This gives the required integral $R$ and hence the five roots. \hfill$\square$

\newpage
\secx{7. Consequences of the obstruction modulo eight}
The proof in \S1 uses only the trace modulo eight and the entries modulo four. In particular, a four-term representation of $\operatorname{diag}(1,5)$ in $M_2(\ZZ/8\ZZ)$ would give exactly the same contradiction.

\textbf{Corollary 1.} For every positive integer $m$ divisible by eight,
\[
                    g(2,4,\ZZ/m\ZZ)=5.
\]
\textit{Proof.} Lift each entry of the target to an integer. Apply the theorem to the lift and reduce the five roots modulo $m$. Conversely, a four-term representation of the image of $\operatorname{diag}(1,5)$ would reduce to one modulo eight, since $8\mid m$. \hfill$\square$

\textbf{Corollary 2.} For the ring $\ZZ_2$ of $2$-adic integers, $g(2,4,\ZZ_2)=5$.

\textit{Proof.} Put $B=M_2(\ZZ_2)$ with the product topology on its four entries. The map
\[
 B^5\longrightarrow B,\qquad (X_1,\ldots,X_5)\longmapsto \sum_{i=1}^5 X_i^4
\]
is continuous. Its image is compact and hence closed in the Hausdorff space $B$. The theorem puts $M_2(\ZZ)$ in the image. Since $\ZZ$ is dense in $\ZZ_2$, this subset is dense in $B$, so the map is surjective. Reducing modulo eight again rules out four terms for $\operatorname{diag}(1,5)$. \hfill$\square$

\end{document}